\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{enumitem}
\setlist[itemize]{leftmargin=*,nosep}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\BP}{\mathcal T_{\mathrm{BP}}}
\newcommand{\pil}{\pi_{\mathrm{link}}(2)}
\newcommand{\E}{\mathbb E}

\newcommand{\qt}{\tfrac{1}{4}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\datum}[2]{#2}
\title{Bounds on the Tur\'an density of triple systems\\with bipartite links}
\author{Matthew Teschke}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove $\datum{shortL}{0.2501827}\le\pil\le\datum{outerU}{0.2510693}$
for triple systems with bipartite vertex links. A hand-checkable recursive
construction on $\datum{smalln}{27}$ types gives
$\datum{smallb}{\frac{727163}{2906552}}$, accounting for
$\datum{share}{98.86}\%$ of our final excess over $\qt$.
We improve it with a joint law on the two bits of each pair in a
$\datum{classes}{96}$-class model, restarting in selected classes.
For the upper bound we retain each root's bipartition and apply ordinary
flag squares on seven vertices. We also determine the exact ordinary
optima at orders four and five and prove that the unique optimal
five-vertex law cannot arise by deletion from any six-vertex law.
\end{abstract}

\section{The density problem}\label{sec:intro}

For a $3$-uniform hypergraph $H$, the link of $x$ has vertex set
$V(H)\setminus\{x\}$ and edges $yz$ for which $xyz\in H$.
Let $\pi_n$ be the maximum of $|H|/\binom n3$ over $n$-vertex $H$
with all links bipartite. Restricting to a uniform subset preserves this
property and preserves density in expectation. Thus $\pi_n$ decreases
weakly to a limit $\pil$. We follow Hou et al.~\cite{Hou}, who write
$\pi_{\mathrm{link}}(t)$ for the corresponding limit with $t$-partite links.

The Erd\H{o}s--S\'os conjecture predicted $\pil=\qt$.
See \cite{MPS}, Section~2.9, Conjecture~13, for the asymptotic
formulation and \cite{FF} for the finite version discussed by
Yang~\cite{Yang}. The first two constructions of Falgas-Ravry and
Vaughan's list \cite{FV} are the circle construction (triangles containing
the centre in their interior) and cyclic triples of a random tournament,
both attributed there to Frankl and F\"uredi. Constructions
$\datum{fvlist}{3}$--$\datum{fvend}{7}$ iterate a single edge, $C_5$,
$H_7$, and two further regular seven-vertex systems, respectively.
Yang \cite{Yang} disproved the conjecture by an unequal blow-up with
tournament fillings. The comparison bounds from \cite{Yang,FV} are
\[
 \datum{yang}{\frac{4384416}{17537639}}\le \pil <
 \datum{fv}{0.258295}.
\]

\begin{theorem}\label{thm:main}
Let $L$ and $U$ denote the exact rational lower and upper bounds,
respectively, given in Appendix~\ref{app:ledger}. Then
$L\le\pil\le U$. Rounding outwards gives
\[
 \datum{floor9}{0.250182704} \le \pil \le \datum{ceil9}{0.251069215}.
\]
\end{theorem}

Section~\ref{sec:lower} proves the lower bound.
For the upper bound one can go directly from Lemma~\ref{lem:ordinary}
in Section~\ref{sec:squares} to Section~\ref{sec:seven}.
Section~\ref{sec:small} gives the small-order results independently.
Section~\ref{sec:replay} describes the computational verification.

\subsection{Rooted partitions}

A model of $\BP$ assigns a bit $b(x,y)$ to each ordered pair of distinct
vertices, modulo independently complementing any whole row. Its primitive
information is the unordered partition at each root, with empty parts
allowed. Write
\[
 d_x(y,z)=b(x,y)\oplus b(x,z),\qquad
 h(x,y,z)=d_x(y,z)d_y(x,z)d_z(x,y).
\]
Here $\oplus$ is addition modulo two. Put $h=0$ on repeated vertices.

\begin{lemma}\label{lem:completion}
Maximizing the density of $h$ in $\BP$ gives $\pi_n$ for every $n\ge3$.
\end{lemma}
\begin{proof}
Choose the bits from bipartitions of the links. Every original edge passes
all three tests. Conversely the link of $x$ in the completed system $h$
crosses the partition in row $x$. Row complementation preserves each test.
\end{proof}

In a limit of models let $P_j$ be the probability that exactly $j$ roots
separate a random triple, and write $\rho=P_3$. For the proportion
$\alpha_x$ of ones in a row put $B=6\E_x(\alpha_x-1/2)^2$, taking
limits of these averages. Passing to a subsequence suffices throughout.
Then
\begin{equation}\label{eq:excess}
 \rho-\qt=\tfrac{1}{2}(P_0-P_2-B).
\end{equation}
Indeed the expected number of separations is
$P_1+2P_2+3P_3=6\E_x\alpha_x(1-\alpha_x)=3/2-B$.
Sampling two distinct partners instead of independent ones costs
$O(1/n)$ before passage to the limit. Subtract $\sum_jP_j=1$.
The same proof is exact for independent partner samples with a specified
conditional row law. Thus an excess requires sufficiently many triples
with no separating root to pay for both the twice-separated triples and
the row imbalance.

\section{Constructions}\label{sec:lower}

\subsection{Self-insertion and a cyclic construction}\label{sec:cyclic}

\begin{lemma}\label{lem:rec}
Let $w$ be a probability vector with at least two positive entries.
For a simple template $F$ with bipartite links, repeating $F$ in all
its classes gives the lower bound
\begin{equation}\label{eq:det}
 \frac{6\sum_{\{i,j,k\}\in F}w_iw_jw_k}{1-\sum_iw_i^3}.
\end{equation}
More generally assign independent labels of law $w$ to vertices.
Given their labels, draw the two bits on each unordered pair independently
of other pairs with law $P_{ij}$, where $P_{ji}=P_{ij}^{T}$.
Use fair tournament laws on the diagonal. Let $f$ be the density in
expectation. If every off-diagonal law incident to a class in $R$ is a
point mass, restarting this construction in each such class gives
\begin{equation}\label{eq:restart}
 F_R=\qt+\frac{f-\qt}{1-c},\qquad c=\sum_{i\in R}w_i^3 .
\end{equation}
\end{lemma}
\begin{proof}
In the deterministic construction add the transversal edges of $F$ and
the internal edges of the copies only. At every vertex the external and
internal links have disjoint vertex sets and each is bipartite. At depth
zero leave the classes empty of edges. Each new level adds the numerator
of \eqref{eq:det} to the preceding probability multiplied by $\sum_iw_i^3$.
Independent letters for each vertex give the asserted geometric limit.

In the second construction an outside vertex sends the same bit to any
two vertices of a restarting class. Only triples wholly in such a class
can change. A fair tournament gives two cyclic orientations among eight,
so $F_R=f-c/4+cF_R$. A pair continues with probability
$\sum_{i\in R}w_i^2<1$ per level, hence all pairs of any finite sample
terminate almost surely. The realized bits certify all the links.
For every sample size some realization attains at least the mean, which
proves both lower bounds. Mixed incidences at a restarting class could
invalidate the argument for triples meeting two classes.
\end{proof}

\paragraph{A construction on $\datum{smalln}{27}$ types.}

Take three copies of a block with matrix $C$, positive integer masses
$m_i$ indexed from zero, and total mass $W$. Put state $01$ from block
$a$ to block $a+1$ modulo three, except for state $10$ from $(a,0)$
to $(a+1,1)$. Reverse the order of the bits when reading backwards.
Use all separated triples. Let $I$ be the unordered edge weight inside
one block and put
\[
 U_0'=\sum_{j:(C_{0j},C_{j0})=(0,1)}m_j,\qquad
 V_1'=\sum_{j:(C_{1j},C_{j1})=(1,0)}m_j .
\]
Before the changes the edge weight is $W^3+3I$. Each exceptional pair
loses the transversals through it. With a third point in either endpoint
block, the opposite endpoint now separates automatically, and the other
two tests are exactly those defining $U_0'$ or $V_1'$. The three pairs
are disjoint. Thus \eqref{eq:det} becomes
\begin{equation}\label{eq:cyclic}
 \frac{6[W^3+3I+3m_0m_1(U_0'+V_1'-W)]}
 {27W^3-3\sum_i m_i^3}.
\end{equation}

For a hand calculation, use the following rows in reading order,
including the zero diagonal.
\[
\begin{array}{ccc}
010100011 & 001101100 & 100010110\\
100010011 & 101001100 & 101010000\\
100011011 & 001010100 & 110010110
\end{array}
\]
For each $i<j$, retain $k>j$ if $C_{ik}\ne C_{ij}$,
$C_{jk}\ne C_{ji}$ and $C_{ki}\ne C_{kj}$. This gives
$\datum{internal}{28}$ triples in a block and $\datum{edgesSmall}{810}$
in the three copies together, including cross-block edges. The two
substitutions in \eqref{eq:cyclic} are shown below.
\[
\begin{array}{crrrrc}
 \toprule
 m & W & \sum m_i^3&I& U_0'=V_1' &\text{density}\\ \midrule
 \datum{wa}{(1,1,3,2,2,1,1,1,1)} & \datum{ca}{13&49&89&7}
 &\datum{smalla}{\frac{2467}{9862}}\\[4pt]
 \datum{wb}{(8,8,23,19,19,9,9,7,7)} &\datum{cb}{109&29053&52395&60}
 &\datum{smallb}{\frac{727163}{2906552}}\\
 \bottomrule
\end{array}
\]
The second row captures $\datum{share}{98.86}\%$ of the improvement
over $\qt$, measured by $(727163/2906552-\qt)/(L-\qt)$.
Mixed pair laws can raise the initial density while deterministic
incidences at selected classes preserve the gain under recursion.

\subsection{The four-term trace formula and the lower bound}\label{sec:trace}

Write $s_{xy}=(-1)^{b(x,y)}$, $S_{ij}=\E(s_{xy}\mid i,j)$ and
$T_{ij}=-\E(s_{xy}s_{yx}\mid i,j)$ for labels $i,j$.
Then $T$ is symmetric. Write $W=\operatorname{diag}(w)$ in this
subsection, and use $\circ$ for entrywise powers.

\begin{lemma}\label{lem:trace}
Before restarting, the density of the independent pair law is
\begin{equation}\label{eq:trace}
 \rho(S,T,w)=\frac{1}{8}\left[1-3w^T(Sw)^{\circ 2}
 -3\Tr(WTWSWS^T)+\Tr((TW)^3)\right].
\end{equation}
\end{lemma}
\begin{proof}
Set $X_x=s_{xy}s_{xz}$ and similarly at $y,z$. The indicator is
$(1-X_x)(1-X_y)(1-X_z)/8$. Conditional on labels $i,j,k$,
pair independence gives
\[
 \E X_x=S_{ij}S_{ik},\quad
 \E X_xX_y=-T_{ij}S_{ik}S_{jk},\quad
 \E X_xX_yX_z=-T_{ij}T_{jk}T_{ki}.
\]
Multiply by $w_iw_jw_k$ and sum. Each singleton and each doubleton
has three placements. This yields \eqref{eq:trace}, including repeated
labels. In particular the fair diagonal gives $S_{ii}=0,T_{ii}=1$.
\end{proof}

An independent way to count uses the first pair's two bits and the
third point's bit towards the first. The remaining bits are forced.
Thus the conditional edge probability is
\begin{equation}\label{eq:direct}
 p_{ijk}=\sum_{a,b,c\in\{0,1\}}
 P_{ij}(a,b)P_{ik}(1-a,c)P_{jk}(1-b,1-c).
\end{equation}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:main}]
The witness has $\datum{classes}{96}$ classes indexed from zero.
The positive class weights and all pair probabilities have common
denominator $\datum{scaleL}{10^{13}}$. List the $\datum{pairs}{4560}$
laws $P_{ij}$ in lexicographic order of pairs $i<j$, with coordinates
$00,01,10,11$. Of these laws, $\datum{pure}{4419}$ are point masses,
$\datum{equal}{86}$ are mixtures supported on $00,11$ and
$\datum{opposite}{55}$ are mixtures supported on $01,10$.
The restart set $R$ consists of $\datum{restarts}{24}$ distinct classes.
We check in integers that the weights and each law are nonnegative
and sum to one, and that every off-diagonal law incident to $R$ is
a point mass.

Compute $f$ from \eqref{eq:trace} and apply \eqref{eq:restart}.
As a second check sum $w_iw_jw_k p_{ijk}$ for $i\le j\le k$ with
multiplicities $1,3,6$ for one, two, three distinct labels. Skip
$i=j=k\in R$ and divide by $1-c$. This conditions on leaving the
recursion. Both calculations reduce to $L$ by integer arithmetic.
Lemma~\ref{lem:rec} now applies.
\end{proof}

\subsection{The effect of simultaneous reversals}

For fixed interiors we give an exact formula for the change in density under simultaneous reversals and an upper bound on the possible gain. The bound need not be attained.

Work with independent points of a probability space
in each of $k$ equal blocks, allowing a joint bit law on a pair and
independent draws on different pairs given the points. Orient the
blocks by a regular tournament ($k$ odd). State $01$ denotes an arrow from its
first to its second endpoint. Internally put
\[
 P(x,z)=\Pr(x\to z),\quad D(x,z)=1-P(x,z)-P(z,x),\quad
 g(x)=\int(P(x,z)-P(z,x))\,dz.
\]
Block subscripts will be understood. Reverse a cross arrow on $xy$ with
probability $r^j_x(y)$ for $x\in B_i,y\in B_j$, using the same probability
from either end. Let $\epsilon_{ij}=1$ on outward and $-1$ on inward
block arrows, and set
\[
 t_i(x)=\sum_{j\ne i}\epsilon_{ij}\int_{B_j}r^j_x(y)\,dy,\qquad
 H_i(x,z)=\sum_{j\ne i}\int_{B_j}
 \Pr(\text{exactly one of }xy,zy\text{ reverses})\,dy .
\]

\begin{proposition}\label{prop:capacity}
The change $\Delta$ in density before any further self-insertion satisfies
\begin{align}
 \Delta&=\frac{3}{k^3}\sum_i\left[
 \int(g_i t_i-t_i^2)-\frac{1}{2}\iint D_i H_i\right],\label{eq:change}\\
 \Delta&\le\frac{3}{4k^3}\sum_i
 \inf_{|f_i|\le D_i}\int(g_i-\operatorname{div} f_i)^2 .\label{eq:capacity}
\end{align}
The infimum is over measurable antisymmetric functions, with
$\operatorname{div} f(x)=\int f(x,z)\,dz$.
\end{proposition}
\begin{proof}
Temporarily orient each internal equal-bit pair by an independent
fair coin. In a tournament law of total mass $k$ and signed degree $a$,
the cyclic weight on unordered triples is
\[
 k^3/6-\tfrac{1}{2}\int((k+a)/2)^2
 = k^3/24-\tfrac{1}{8}\int a^2.
\]
Indeed the subtracted term counts transitive triples at their source
and $\int a=0$. Regularity makes the initial signed degree $g_i$,
changing to $g_i-2t_i$. Subtract the weights and multiply by $6/k^3$.
Internal triples cancel from this comparison. A tied internal pair
cannot form an edge with an outside point, since its two endpoints
would need opposite internal bits if the outside point separates.
The temporary orientation instead succeeds with probability one half
on disagreement and zero otherwise. Initial disagreement is zero.
Dividing the integral over the internal pair by two for order gives the
second term of \eqref{eq:change}.

Now $H_i(x,z)\ge |t_i(x)-t_i(z)|$ by the triangle inequality.
Suppressing $i$, antisymmetry gives
\[
 2\int t\operatorname{div} f
 =\iint f(x,z)(t(x)-t(z))\,dx\,dz\le\iint DH .
\]
Use $(g-\operatorname{div} f)t-t^2\le(g-\operatorname{div} f)^2/4$
and take the infima.
\end{proof}

For clarity, on just one boundary $A\to B$ of the three-cycle with
block mass $W$, write $r=r(x,y)$ for $x\in A,y\in B$. The change
in unordered weight is exactly
\[
 \int_{A^2B}P(x,z)r(1-r(z,y))
 +\int_{AB^2}P(w,y)r(1-r(x,w))-W\int_{AB}r .
\]
The singleton must see just one reversal, giving the two products.
The last term loses all transversals through a reversed pair. If all
boundaries change, a transversal with reversal indicators $r,s,t$
survives precisely when all agree. Its change is
$-r-s-t+rs+st+tr$, explaining why separate single-boundary losses
cannot simply be added.

For example, split each of three cyclic blocks into equal halves, put
$00$ within each half and orient all pairs from the first half to the
second. Then $g=\pm 1/2$ is constant on each half and $D$ vanishes
between halves. Every admissible divergence integrates to zero on
each half. Thus $f=0$ minimizes the integral at $1/4$ in each block,
and \eqref{eq:capacity} gives $1/48$. Yet the maximum gain is zero.
A triple in one half sees only zeros. Two points in one half would
both have to send ones to a third point in another half, which would
then send zeros to both. On distinct
halves, sample one point per half. The resulting tournament initially
has degrees $2,2,2,3,3,3$, minimizing $\sum_v\binom{d^+(v)}2$ and hence
maximizing the cyclic count. All triples of halves have equal weight,
so the same upper bound holds after averaging over random reversals.

\section{Flag squares and extremal constraints}\label{sec:squares}

\subsection{The ordinary relaxation}

We use the sampling form of the flag algebra method \cite{Raz}.
Anchor each row by setting its first off-diagonal bit to zero.
For $m\ge2$ this leaves $m(m-2)$ bits. Pack them in row order, low
bit first, and take the least integer under relabelling, reanchoring
after each permutation. For labelled roots fix them pointwise in
this minimization. A type $\sigma$ is a representative on $t$ roots.
A flag of size $\ell$ extends this labelled type by $\ell-t$
unlabelled vertices. Index flags by increasing code, except where an
explicit extension index is given below.

For $2\ell-t\le m$, sample an ordered tuple of $t$ roots in a model
$H$ and two disjoint wings of $\ell-t$ further vertices uniformly.
The symmetric moment matrix $M_H^\sigma$ is the mean of
$(e_i e_j^T+e_j e_i^T)/2$ for the two flag indices, with weight zero
unless the root code equals $\sigma$, in which case the weight is
$t!/|\Aut(\sigma)|$. Divide by all placements. Equivalently, choose the
root set and average over all its alignments with its representative.
These conventions include the probability of the unlabelled type.

Let $U_m^*$ maximize $\E_\mu d(H)$ over laws $\mu$ on unlabelled
$m$-models with $\E_\mu M_H^\sigma\succeq0$ for all these tests,
where $d(H)$ is edge density. For each root size it suffices to take
the largest admissible $\ell$, since forgetting random wing vertices
acts by a congruence. A test without extra vertices or with only one
flag is automatic. Maxima exist by compactness.
If a placement leaves a vertex unused, one can also adjoin that vertex
as a new root and then forget it on both flags. In detail, condition
on the extended root type, restrict each extended flag to the original
roots and its wing, and sum over the new root types and alignments.
Each summand is a nonnegative multiple of a congruence of the larger
moment. The marginal placement is uniform, so this recovers the
original moment. In particular the even-root families suffice at
order six.

\begin{lemma}\label{lem:ordinary}
For positive semidefinite matrices $Q_\sigma$ (with flag size implicit),
\[
 \pil\le U_m^*\le
 \max_H\left[d(H)+\sum_\sigma\langle Q_\sigma,M_H^\sigma\rangle\right].
\]
\end{lemma}
\begin{proof}
Take a convergent subsequence of $m$-sample laws of maximum models.
Given the ordered roots, sampling both wings independently gives a
conditional outer product of the common flag distribution. Conditioning
on disjointness changes each entry by $O(1/n)$ for fixed $m$.
Thus the limit is feasible and has the desired density. For every
feasible law the added mean contractions are nonnegative, since
$\Tr(QM)=\Tr(Q^{1/2}MQ^{1/2})\ge0$ for PSD matrices.
\end{proof}

\subsection{Tests valid at an extremum}

For this subsection put $\rho=\pil$ and work with maximum finite
completed models. Let $p_{abc}$ be the conditional proportions of
$(d_x,d_y,d_z)=(a,b,c)$ over third vertices $z$ for fixed $x,y$.
With $D_n(x)=\deg(x)/\binom{n-1}2$ we have
\begin{equation}\label{eq:clone}
 p_{111}\ge\max(p_{011},p_{101},p_{001}),\qquad
 |D_n(x)-D_n(y)|\le 2/(n-1).
\end{equation}
Indeed flipping either or both pair bits changes only triples through
that pair, and the other three entries are exactly the alternative
success rates. Replacing $x$ by a clone of $y$ copies both incidences
to every third point. No edge uses both clones since no third point
separates them. The gain is $\deg(y)-\deg(x)-\deg(x,y)\le0$.
Interchange $x,y$ and use $\deg(x,y)\le n-2$. In particular
$D_n(x)$ converges uniformly to $\rho$.

\begin{proposition}\label{prop:weight}
At a limiting extremum, write $A^\sigma$ for the moment of two
one-point flags over $\sigma$ and $B^\sigma$ for the same moment
weighted by $h(x,y,z)$, where $x,y$ are their new points and $z$ is
fresh. Then
\begin{equation}\label{eq:weight}
 \rho A^\sigma-B^\sigma\succeq0 .
\end{equation}
\end{proposition}
\begin{proof}
Use independent uniform vertices with replacement. For any bounded
centred $f$, give vertex $x$ mass $(1\pm tf(x))/n$ for small fixed
$t>0$. Each resulting transversal density is at most $\rho$ by
arbitrarily large independent blow-ups. Averaging cancels the odd terms,
giving $\E h+3t^2\E h(x,y,z)f(x)f(y)\le\rho$. Since $\E h\to\rho$,
the quadratic term is at most $o(1)$ uniformly for a fixed bound on
$f$. For arbitrary bounded $f$, apply this to $f-\E f$ and use
\eqref{eq:clone} on the cross terms. Thus
\[
 \E h(x,y,z) f(x)f(y)\le \rho(\E f)^2+o(1).
\]
For each root tuple take $f$ to be an arbitrary fixed linear combination
of its one-point flag indicators, zero on the roots. Average with the
type weight. Excluding collisions costs $o(1)$, proving the assertion.
Increasing the cutoff $\rho$ preserves PSD by Lemma~\ref{lem:ordinary}'s
sampling argument.
\end{proof}

\paragraph{Adding point masses.}
Let $\mu_n$ be uniform and put $C_n(x,y)=\E_z h(x,y,z)$, with
$C_n(x,x)=0$. First sample a fixed number of roots $r_j$ independently
from $\mu_n$. For uniformly bounded $f_r$ and fixed $a_j$, put
\[
 d\eta_r(x)=f_r(x)\,d\mu_n(x)+\sum_j a_j\,d\delta_{r_j}(x).
\]
For every bounded weight $w(r)\ge0$ and fixed $\lambda\ge\rho$,
\[
 \liminf_n \E_r\left[w(r)\iint(\lambda-C_n(x,y))\,d\eta_r(x)\,d\eta_r(y)\right]\ge0 .
\]
This is an averaged assertion. Excluding coincidences among independent
draws costs $O(1/n)$ by boundedness. The two occurrences of a single
atom in a self-term remain identical.

To see this, for $x\ne y$ the codegree $C_n(x,y)$ is the maximum over the
four choices of bits on $xy$ by \eqref{eq:clone}. Replace each of these
four averages by its empirical average on the same $s$ independent
witnesses. Each has expected absolute error at most $1/\sqrt{s}$ by
variance, so the maximum has error at most $4/\sqrt{s}$. Except on
the diagonal the result is constant on pairs of cells defined by both
incidences to every witness, using a separate symbol for coincidence.
Choose witnesses with mean absolute error $O(s^{-1/2}+1/n)$ and take
the actual cell means $\bar C_n$, at most doubling this error by conditional
averaging. The number of cells is bounded in terms of $s$ alone.

Spread each atom uniformly over its cell, discarding tuples meeting
cells of mass below $\varepsilon$. The discarded probability is
$O_s(\varepsilon)$, and for fixed $s,\varepsilon$ the new density is
uniformly bounded. The preceding proof applies. For $\bar C_n$ this
spreading preserves the form exactly. For $C_n-\bar C_n$ the expected
absolute error on cross terms and distinct atom pairs is bounded by a
constant times its mean absolute value, since a uniform point resampled
in its cell is uniform and independent roots can be resampled independently.
The bounded coefficients permit dropping the type and discard indicators
in this estimate. The atom self-terms only increase on returning from
the spread measure to the actual atoms, since $C_n(x,x)=0$ and $C_n\ge0$.
Let $n$ tend to infinity, then $\varepsilon$ to zero and $s$ to infinity.
This proves the claim. Taking just atoms gives the pointwise test,
and including one-point flags gives the mixed test.

\section{Small orders and obstructions}\label{sec:small}

\subsection{Two algebraic optima}

\begin{theorem}\label{thm:small}
For the ordinary tests,
\[
 U_4^*=\datum{four}{\frac{5+\sqrt{61}}{48}},\qquad
 U_5^*=\datum{five}{0.255481303854}\ldots .
\]
The exact value of $U_5^*$ is the $\datum{uindex}{121}$st coordinate
of the isolated root described below.
Its optimal model law is unique and does not extend to six vertices.
\end{theorem}

\begin{proof}
The nontrivial $(t,\ell)$ are $(2,3)$ at four and
$(1,3),(2,3),(3,4)$ at five. For each order, enumerate all anchored
words and take the permutation orbit of each least unseen word.
For flags use only permutations fixing the roots. Let $N$ count all ordered
root tuples with an unordered pair of disjoint wing sets, before
discarding any root types. For each placement matching $\sigma$ with
flags $i,j$, add to $m!M_H^\sigma$ the matrix
\[
 \frac{m!}{2N}\frac{t!}{|\Aut(\sigma)|}
 (e_i e_j^\top+e_j e_i^\top).
\]
For $(m,t,\ell)=(5,1,3)$ there are five roots to choose from and
three partitions of the remaining four vertices into pairs.
Thus $N=5\cdot3=15$ and the leading factor is $4$.
The integer tables scale the moments by $\datum{facfour}{24}$ and
$\datum{facfive}{120}$, respectively.

At order four the certificate gives a probability mass for each
model and an eight-dimensional dual Gram matrix. Both are specified
by rational coefficients in the basis $1,\sqrt{61}$, with a common
denominator for each set of coefficients. The verifier checks nonnegative
masses of sum one, the claimed objective, and all $\datum{orbfour}{19}$
dual score inequalities. For both the mean moment and Gram it uses
symmetric elimination. A positive pivot permits replacing the remaining
block by the pivot times its Schur complement, and a zero pivot
requires a zero remaining row. Signs in the quadratic field follow
by comparing squares when terms have opposite signs. These matching
feasible values suffice by Lemma~\ref{lem:ordinary}.

At order five let $S$ be the certified support of $\datum{support}{120}$
model codes. For block $b$ let $M_{bh}$ denote the scaled moment on
model $h$ transformed by congruence with the integer column matrix
of that block. There are $\datum{blocksFive}{13}$ main blocks.
For every $h\in S$ we verify the following properties. For each type
the columns of the main and auxiliary blocks together span the original
space (their row Gram is positive definite). The joint congruence is block
diagonal, with extra blocks equal to three times their corresponding
main blocks. In each main block of dimension $d$ only the first $z$
rows and columns can be nonzero. Thus checking the mean main blocks
suffices. Dual Grams lift by multiplying on the left by the corresponding
column matrix and on the right by its transpose, then summing by type.

Use variables $y_h$ on $S$, the value $u$, and entries of factors
$L_b$ with $c$ columns. In zero-based column $j$ the variables occupy
$j\le i<z$, in block, column, then row order. Entries above the
diagonal vanish. The remaining fixed entries and the factors $F_b$
vanishing on the first $z$ rows have common denominator $10^{60}$.
Put $Q_b=L_bL_b^T+F_bF_b^T$, $X_b=\sum_{h\in S}y_h M_{bh}$.
The square system $P=0$ consists of
\[
\begin{aligned}
 12e_h-120u+\sum_b\langle M_{bh},Q_b\rangle&=0 &&(h\in S),\\
 120(1-\textstyle\sum_{h\in S} y_h)&=0,\\
 2(X_b L_b)_{ij}&=0 &&(j\le i<z,\ 0\le j<c),
\end{aligned}
\]
where $e_h$ counts edges. The isolating box for the $\datum{dimfive}{349}$ variables
has a rational centre $x_0$ with common denominator $10^{60}$ and
radius $r=\datum{box}{10^{-30}}$ in the maximum norm.

Write $J=P'$ and let $C$ be the certified approximate inverse of
$J(x_0)$, with common denominator $10^9$. Integer arithmetic gives
\[
 \|P(x_0)\|_\infty<10^{-48},\qquad
 \|C\|_\infty<10^7,\qquad
 \|I-CJ(x_0)\|_\infty<1/4 .
\]
Matrix norms are maximum absolute row sums. Each score has at most
$13\cdot32^3$ variable quadratic terms of coefficient at most $10^5$
in absolute value, and each factor equation at most $120\cdot32$
of size at most $2\cdot10^5$. These follow from the checked dimensions
and entry bounds. Each term changes its derivative row sum by at most
twice its coefficient magnitude times $r$. Hence
$\|J(x)-J(x_0)\|_\infty<10^{12}r$ on the box.
The map $x\mapsto x-CP(x)$ has Lipschitz constant below $1/2$ and
moves the centre by less than $10^{-41}$. It maps the closed box into
itself. Its unique fixed point is a zero since $C$ is invertible.
The Jacobian there is nonsingular. This also proves algebraicity, since
a nonsingular zero is an isolated complex component of a rational
polynomial system (equivalently, apply elimination after adjoining
a reciprocal of the Jacobian determinant).

The weights and leading diagonal entries exceed $10^{-25}$ at the
centre, so remain positive. Off support the score residuals are below
$-10^{-12}$ at the centre and change by less than $10^{15}r$ by the
same counts and the checked factor bound $100$ at the centre.
On indices $c,\ldots,z-1$ the checker proves
$X_b-10^{-12}I$ positive definite at the centre by exact leading
minors. The change has norm at most $32\cdot120\cdot10^5r$.
Moreover $L_b^TX_bL_b$ is symmetric and strictly upper triangular by
the factor equations, hence zero. The only possible nonzero rows of
$X_bL_b$ are in its first $c$ rows, where the leading part of $L_b$
is invertible. Thus $X_bL_b=0$. The columns restricted to the first
$z$ coordinates and the last $z-c$ coordinate vectors there span that
space. This proves $X_b\succeq0$ and $\langle X_b,Q_b\rangle=0$.
Averaging the score equations gives equality of primal and dual values.

Strict slack forces every optimal law onto $S$. Its PSD moments must
also annihilate the $L_b$, by zero total pairing. The difference of
two optimal laws, extended by zeros in the other coordinates, would
therefore be in the kernel of $J$ at the solution. This proves uniqueness.

Finally put $B=\{\datum{lost}{4851,5867,14259}\}$. For every six-model
the checker deletes each vertex and recanonicalizes. Exactly
$\datum{allowed}{513}$ orbits have every deletion in $S$, and their
deletions cover $S\setminus B$. In fact $n_B\le 2n_{S^c}$, where $n_T$ counts
deletions in $T$. A violation would have a deletion in $B$.
Relabel it onto the first five vertices in canonical order. Five bits
towards the last vertex and four bits back give just
$3\cdot 2^9=\datum{shortcheck}{1536}$ extensions to check.
The factor is sharp. Word $\datum{sharpword}{15239326}$ has deletion
codes $\datum{sharpdeletions}{14,4851,4851,4700,4729,4731}$ in decreasing
order of the deleted vertex, with only $4731$ outside $S$.
Averaging the inequality contradicts the positive optimal mass on $B$
and zero mass outside $S$.
\end{proof}

\subsection{What six vertices can certify}

Write O for $(0,3),(2,4),(4,5)$, the ordinary order-six families.
Use the same canonical type weights as above and the cutoff
$\lambda=\datum{cutoff}{0.251596756}$ for the following additions.

\begin{itemize}
\item W is Proposition~\ref{prop:weight} on three roots. P is the
pointwise matrix on five roots with diagonal $\lambda$ and
off-diagonal $\lambda-h(r_i,r_j,z)$, averaged with a fresh witness $z$.
\item M multiplies $d_z(d_x+d_y-1)$ by each flag indicator on five
vertices with ordered roots $x,y$ and uses $z$ outside that flag.
L uses the first two roots of each canonical three-root type as $x,y$
and multiplies the same witness term by the symmetric product of two
one-point flags. The conditional mean over $z$ is $p_{111}-p_{001}$.
By \eqref{eq:clone}, multiplying by an indicator or by a conditional
square and excluding collisions in the limit gives the M inequalities
and the L matrices, respectively.
\item E uses a four-set $R$ marked at $r$, with outside pair $x,y$.
Average $4h(r,x,y)-\sum_{s\in R}h(s,x,y)$ against each marked type.
The limits vanish by uniform degree convergence. Summing over marks
allows omission of one orbit per underlying type.
\end{itemize}

\begin{proposition}\label{prop:six}
Let $V_6$ be the optimum with tests O, W, M, L, E and P. Then
\[
 \datum{sixlo}{0.2515499} \le V_6 \le \datum{sixup}{0.2515777}.
\]
The same bounds hold if P is omitted. The endpoints are rounded
outwards from the exact rational bounds in Appendix~\ref{app:ledger}.
The upper bound also holds for $\pil$.
\end{proposition}
\begin{proof}
The ordinary order-six dual certificate gives
\begin{equation}\label{eq:ordinarysix}
 U_6^*\le\datum{ordinary12}{0.251596755926}<\lambda .
\end{equation}
We round the maximum score upwards after evaluating all
$\datum{orbsix}{25112}$ models, using $(I+R^TR)/10^{24}$ with placement
denominators $\datum{sixplaces}{10,90,360}$ for the three families.
Thus the cutoff is valid. The strengthened dual certificate uses the
same Gram rule with divisor $10^{18}$. The M multipliers are nonnegative
and the E multipliers unrestricted, with the same divisor. Average over
all placements as specified above. After including the type weights the
coefficients have form $(a+b\lambda)/720$ with integral $a,b$.
The maximum score at common denominator $720\cdot10^{27}$ gives
the exact strengthened upper bound. This uses $\datum{nw}{4}$ W blocks,
as many L blocks, $\datum{nm}{5728}$ margins and $\datum{ne}{33}$
equalities in addition to O. All mean corrections are nonnegative
at a limiting extremum.

For the lower bounds, each of the four primal laws assigns nonnegative
integer masses of total $N$ to the models. Its objective is the weighted
edge sum divided by $20N$. The table gives each objective rounded down.
Appendix~\ref{app:ledger} gives the exact values.
\[
\begin{array}{lc}
 \toprule
 \text{Tests}&\text{Primal objective}\\ \midrule
 \mathrm{O}      & \ge \datum{po7}{0.2515959}\\
 \mathrm{OML}    & \ge \datum{pair7}{0.2515800}\\
 \mathrm{OWML}   & \ge \datum{before7}{0.2515719}\\
 \mathrm{OWMLEP} & \ge \datum{pall7}{0.2515499}\\
 \bottomrule
\end{array}
\]
The verifier adds every placement and its transpose and tests the
scalar signs and zeros exactly. For the last law it also verifies a
nonzero kernel vector of the ordinary pair matrix. Deleting a coordinate
nonzero on that vector suffices, since vectors can be reduced modulo
the kernel to vanish there. On the remaining principal matrix and
every other matrix it subtracts a positive diagonal margin and tests
strict positivity. After positive rescaling, truncation towards zero
followed by subtraction of the dimension on the diagonal produces a
Loewner lower bound, since the symmetric error has row sum norm at
most the dimension. The same correction after each Schur step bounds
the error in the truncated pivot correction. Positive pivots prove
positivity by induction. The entry cap $3\cdot10^{18}$ keeps pivot
products below $2^{127}$. For the dual, at most $136$ rows with entries
bounded by $10^{10}$ give Gram numerators at most $1+136\cdot10^{20}$.
The total absolute placement weight is at most $3+1+1+1+3+25$ even
including P, so the scaled sums fit signed $128$-bit integers.
\end{proof}

The last primal value limits improvement within these tests at the
stated cutoff. It provides no hypergraph construction and imposes no
limitation on additional tests.

\section{Seven vertices and the next order}\label{sec:seven}

\subsection{Coverage and normalizations}

For reference, the numbers of unlabelled models at orders four through
eight are
\[
 \datum{orbits}{19,\quad 360,\quad 25112,\quad 6975976,\quad 7030565576}.
\]
Here is a direct count. For a permutation with cycle lengths $l_i$,
one row determines all rows in its cycle. On returning, the power
$l_i$ of the permutation acts on the remaining positions with
$c_i=\sum_j\gcd(l_i,l_j)-1$ cycles. A fixed partition can be constant
on those cycles or can alternate on every cycle if all their lengths
are even. Write $\epsilon_i=1$ in the latter case and zero otherwise.
Modulo global row complementation there are $2^{c_i-1+\epsilon_i}$
choices. Multiply over cycles and average over permutations. Each
orbit contributes one by orbit-stabilizer.

The scan for Theorem~\ref{thm:main} needs no canonical labelling at order seven. The six-vertex
orbit routine partitions all $\datum{sixwords}{16777216}$ words by
$\datum{perms}{720}$ permutations, checking disjointness and orbit
size times stabilizer order. Any deletion of a seven-model can be
transported to a six-representative. The six old rows acquire one
independent bit each and the new row has five free bits. Thus
\[
 \datum{orbsix}{25112}\times\datum{ext}{2048}=\datum{present}{51429376}
\]
presentations cover every model. Duplications do not affect a maximum.

Use the six ordinary families in the table. The first three are evaluated
on a deletion, then averaged over the seven deletions. The last three
are evaluated directly. The six-score includes the density, and each
triple survives four deletions, so this also gives the correct objective.
\[
\begin{array}{crrr}
 \toprule
 (t,\ell)&\text{types}&\text{flags per type}&\text{placements}\\ \midrule
 (0,3)&\datum{rowO}{1&4&10}\\
 (2,4)&\datum{rowT}{1&136&90}\\
 (4,5)&\datum{rowF}{19&128&360}\\
 (1,4)&\datum{rowI}{1&52&70}\\
 (3,5)&\datum{rowH}{4&2080&105}\\
 (5,6)&\datum{rowV}{360&512&21}\\
 \bottomrule
\end{array}
\]
The first three placement counts use ordered roots, as in
Section~\ref{sec:squares}. The last three use root sets and unordered
pairs of wings. Thus for $a=\ell-t$ they have
$\binom7t\binom{7-t}a/2$ placements. Use the same alignment on both
wings. For five roots the index packs the five old rows' new bits
relative to their old anchors, then the four free bits of the new row,
low bit first.

There are $\datum{grams}{386}$ Gram matrices with scale
$S=\datum{scaleU}{10^{12}}$. Average over root automorphisms exactly
once. For ordered root placements use $(I+R_\sigma^TR_\sigma)/S^2$
directly, since the average is implicit in the sum with type weights.
For an unordered root set choose any alignment and use
\[
 Q_\sigma=\frac{1}{|A|S^2}\sum_{p\in A}
 P_p^T(I+R_\sigma^TR_\sigma)P_p,\qquad A=\Aut(\sigma),
\]
where $P_p$ permutes flags. The result is independent of that alignment.
For example, the six-vertex $(4,5)$ test has $\binom{6}{4}=15$ root sets
or $15\cdot4!=360$ ordered placements. Both conventions give the
same contraction. All Grams are positive definite by the identity term.

\subsection{The exhaustive score calculation}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:main}]
The order-seven dual certificate gives an integer factor with one
column per flag for each type in the six families above. The first
$\datum{initial}{26}$ factors correspond to the first five families.
The remaining factors are indexed by five-root types. In the three-root
family, columns can be pooled only when their lists of values agree
under all simultaneous actions of the root automorphism group.
The identity term is added separately.

To clear the outer averages use
\[
 \datum{lcm}{\operatorname{lcm}(7,70,105,21)=210},\qquad
 D=\datum{den}{75600}S^2=360\cdot210 S^2.
\]
A six-score numerator at divisor $360 S^2$ gets weight
$\datum{delwt}{30}$ for each deletion. The new weights per alignment
are $\datum{newwt}{1080,\ 720/|A|,\ 3600/|A|}$, respectively.
These are integers since the groups divide the corresponding root
factorials. Evaluating the score on every presentation
gives $\max_H D\,\mathrm{score}(H)=DU$. Appendix~\ref{app:ledger}
records this integer maximum and the reduced fraction $U$.
The presentation with base $\datum{base}{92503}$ and extension
$\datum{extension}{1247}$ attains the maximum. In increasing bit order, the low
six bits give $b(i,6)$ for $i=0,\ldots,5$ in the old row gauges.
The next five give $b(6,j)$ for $j=1,\ldots,5$, with $b(6,0)=0$.
For this extension the two strings, low bit first, are
$\datum{bits}{111110,\ 11001}$. We index presentations by $2048b+e$,
where $b$ is the zero-based index of the base in increasing code order
and $e$ is the extension. An independent check sums over all permutations
at this presentation and recovers the same score from the density
and six contractions.

For the main score the rank cap $256$ and entry cap $10^{14}$ bound
every unscaled Gram entry by $1+256\cdot10^{28}$ in absolute value.
Each normalized family has total weight one. Even summing absolute
values before cancellation, the scaled score is bounded by
$75600[S^2+6(1+256\cdot10^{28})]<2^{127}$.
Individual dot products and sums over at most $120$ alignments also
fit. Signed overflow traps are enabled. Division by $D$ gives $U$.
Lemma~\ref{lem:ordinary} proves the theorem.
\end{proof}

\subsection{Slack in the ordinary relaxation}\label{sec:slack}

Combining the two proofs gives
\[
 L \le \pil \le U_7^* \le U .
\]
The same bracket holds with degree equalities added, by taking maximum
finite models in \eqref{eq:clone}. The exact $U_7^*$ remains open.

\paragraph{Strict slack.}
A positive semidefinite mean moment of dimension $d$ and entry sum $p$
has trace at least $p/d$ by testing the unit constant vector. The type
masses sum to one in each family. Thus the six identity terms give
\[
 U_7^* \le U - 10^{-24}\left(
 \frac{1}{4}+\frac{1}{136}+\frac{1}{128}+\frac{1}{52}+
 \frac{1}{2080}+\frac{1}{512}\right) < U ,
\]
a saving of about $\datum{slack}{2.87}\times10^{-25}$.

\subsection{A quotient obstruction at order eight}\label{sec:entropy}

\begin{proposition}\label{prop:entropy}
Retaining on each triple just the parity of its three separation bits
and the mark that they are all equal (the $000,111$ cases) leaves at
least $\datum{quotientgoal}{4509697101}$ unlabelled quotient models
on eight vertices.
\end{proposition}
\begin{proof}
The two retained bits determine the number of separating roots exactly.
Let $q$ send a labelled model to the list of these counts. Choose $X$
uniformly among the $N=2^{48}$ labelled models by taking the $56$
directed bits $b_{ij}=b(i,j)$ independently and fairly. Each model has
$2^8$ representatives under row complementation.

Write $f_y=|q^{-1}(y)|$ and $F(X)=f_{q(X)}$. A uniform input hits
fibre $y$ with probability $f_y/N$, so $\E F(X)=\sum_y f_y^2/N$.
Summing $(f-1)(f-2)\ge 0$ over the nonempty fibres of sizes $f$ gives
\[
 |\operatorname{im}q|\ge\frac{3N-\sum_y f_y^2}{2}
 =\frac{N}{2}(3-\E F(X)).
\]

To compute this size-biased mean, put $s_{ij}=b_{ij}\oplus b_{ji}$.
The parity on $ijk$ is $s_{ij}\oplus s_{ik}\oplus s_{jk}$. For a second
model in the fibre, the differences $u_{ij}=s'_{ij}\oplus s_{ij}$
therefore sum to zero modulo two on every triangle. Taking $c_1=0$ and
$c_i=u_{1i}$ for $i\ne 1$ gives $u_{ij}=c_i\oplus c_j$. Complementing
row $i$ of the second representative when $c_i=1$ aligns $s'$ with $s$.
The only remaining row gauges preserving $s$ are to change no rows or
all rows. Thus, relative to a fixed representative of $X$, each fibre
member corresponds to exactly two complementary sets $A$ of unordered
pairs on which both directed bits are toggled.

A triangle with all or none of its pairs in $A$ is unchanged. In a
mixed triangle let $ij$ be the unique pair whose membership differs
from the other two. Only the separation bits at $i,j$ toggle. Their
sum is preserved precisely when they differ, giving one equation over
$\mathbb F_2$,
\[
 b_{ij}\oplus b_{ik}\oplus b_{ji}\oplus b_{jk}=1.
\]
For a fixed $A$ the probability that all equations hold is zero for an
inconsistent system and $2^{-r(A)}$ for a consistent one of coefficient
rank $r(A)$. Counting the two toggle sets per member gives
\[
 \E F(X)=\frac{1}{2}\sum_{A\ \text{consistent}}2^{-r(A)}.
\]

We evaluate the sum by binary elimination. Among the $2^{21}$ pair
sets on the first seven vertices, taking the least bit mask under all
$7!$ permutations gives $\datum{quotientreps}{1044}$ representatives.
For each, append all $2^7$ choices of pairs incident with vertex eight
and weight each system by the size of the original seven-vertex orbit.
This is exact since each relabelling permutes these choices bijectively
and preserves rank and consistency. The $\datum{quotientsystems}{133632}$
systems have total weight $2^{28}$. Inconsistent systems account for
weight $\datum{quotientbad}{32365536}$.
At orders four and five, direct enumeration of the anchored partition
words gives the same means as the rank sum,
$\datum{quotientfour}{\frac{81}{16}}$ and
$\datum{quotientfive}{\frac{1579}{256}}$, respectively.

At order eight the sum gives
$\E F(X)=\datum{quotientmean}{\frac{58686884269}{34359738368}}$.
Each unlabelled quotient has at most $8!$ labellings, so their number
is at least
\[
 \left\lceil\frac{2^{48}(3-\E F(X))}{2\cdot8!}\right\rceil
 =\left\lceil\datum{quotientlower}{\frac{284110917344}{63}}\right\rceil
 =\datum{quotientgoal}{4509697101}.
\]
\end{proof}

\paragraph{Computer-free entropy control.}
One can prove a lower bound of more than $\datum{entropygoal}{6\cdot10^8}$
unlabelled quotients by hand. Let $X_t$ be the restriction of a uniform
labelled model to its first $t$ vertices, $Y_t=q(X_t)$, and use base-two
entropy. On four vertices the number of odd triples is even since each
pair enters two parities. For a fixed parity pattern the fibre sizes
are as follows, with multiplicities in brackets.
\[
\begin{array}{cl}
 \toprule
 \text{odd triples}&\text{sizes}\\ \midrule
 0&\datum{fiberA}{9,\ 4^{[4]},\ 1^{[7]}}\\
 2&\datum{fiberB}{10,\ 4^{[2]},\ 3^{[2]},\ 2,\ 1^{[6]}}\\
 4&\datum{fiberC}{12,\ 2^{[10]}}\\
 \bottomrule
\end{array}
\]
To check a row, fix $s_{1i}=0$ by row complements. The parities on
$1ij$ then specify $s_{ij}$. Fix $b_{12}=0$ by the remaining common
complement. For the other five pairs $i<j$ take all $2^5$ choices of
$b_{ij}$, set $b_{ji}=s_{ij}\oplus b_{ij}$ on every pair and tally
the four marks. The three rows represent $1,6,1$ parity patterns by
symmetry. Over all fibre sizes $l$ with these multiplicities,
$\prod_l l^l<2^{2\cdot256}$, giving $H(X_4\mid Y_4)<2$.

Given $X_t$, fix the old rows. The parities on $ij*$ determine the
incident $s_{i*}$ up to a common complement, which we fix by the new
row gauge. Alternatives thus toggle both bits on a subset of incident
pairs. A subset of size $k$ affects $m(t,k)=\binom t2-\binom{t-k}2$
triples. In each, the two toggled separation bits must differ.
Conditional only on the raw new incidences, this tests one fair old
bit if one incident pair toggles, or the XOR of two if both toggle.
Distinct triples test independent old pairs. Averaging over the raw
bits, the expected number of surviving false alternatives is therefore
\[
 b_t=\sum_{k=1}^t\binom tk 2^{-m(t,k)}.
\]
Since $\log_2 l\le l-1$ for a fibre of size $l$, we have
$H(X_{t+1}\mid X_t,Y_{t+1})\le b_t$.

Restrictions are deterministic, so the chain rule and conditioning give
\[
 H(X_8\mid Y_8)<2+\sum_{t=4}^7 b_t
 =\datum{entropy}{\frac{3696549}{1048576}}<\frac{53}{15}.
\]
Since $H(X_8)=48$, the labelled support of $Y_8$ exceeds
$2^{48-53/15}$. Dividing by $8!$ gives the stated strict bound, as
one checks by raising both sides to the fifteenth power.

\section{Computational verification and data availability}\label{sec:replay}

The verification programs are independent of the numerical searches.
They use exact integer and rational arithmetic and require no numerical
solver. The Python programs use only the standard library of Python 3.10
or later. The C++17 programs use signed $128$-bit integers with overflow
traps.

For the lower bound in Theorem~\ref{thm:main}, the trace formula and
the direct sum over triples give the same value $L$ for the
$\datum{classes}{96}$-class witness. For the upper bound, the verifier
reconstructs the $\datum{grams}{386}$ Gram matrices and evaluates the
score on all $\datum{presentCount}{51{,}429{,}376}$ seven-vertex
presentations. A separate sum over ordered placements confirms the
score at a maximizer. The exhaustive scan establishes maximality.

At orders four through six the checks cover the algebraic optima,
the deletion obstruction and the primal and dual certificates.
For Proposition~\ref{prop:entropy}, orbit enumeration and elimination
over $\mathbb F_2$ give the weighted rank sum. Further checks cover
the constructions in Appendix~\ref{app:lower} and the diagnostic tests
in Appendix~\ref{app:seven}. Appendix~\ref{app:ledger} records the
exact bounds and the resources used for verification.

The verification scripts and certificate data are available from
the author upon request and will be archived in a permanent repository
upon final publication.

\appendix
\section{Other constructions and the lower-bound search}\label{app:lower}

\subsection{Yang's template and its optimal recursive weights}

Yang's template has rows specified by the following sets of ones,
written as digit strings in order from vertex zero \cite{Yang}.
\[
 \datum{ysides}{1368,\ 038,\ 01457,\ 025678,\ 025678,\ 01247,\ 0358,\ 038,\ 0137}.
\]
Applying Lemma~\ref{lem:completion} gives exactly the
$\datum{ye}{24}$ listed edges among $\datum{yt}{84}$ triples.
With masses $m=\datum{ym}{(21,7,35,162,160,7,21,35,49)}$ they contribute
$\datum{yc}{4758124}$ transversal edges. On $s$ points use the cyclic
tournament of the least odd order at least $s$, deleting a point if
necessary. Subtracting $\sum_x\binom{d^+(x)}2$ from $\binom s3$ counts
cyclic triples since each transitive triple has one source. The outdegrees
are all $(s-1)/2$ for odd $s$, and split equally between $s/2$ and $s/2-1$
otherwise. This gives $\datum{yi}{357028}$ internal edges, hence
$\datum{yh}{5115152}$ edges on $\datum{yn}{497}$ points. A balanced
blow-up gives $6|H|/(\sum m_i)^3$, the comparison fraction above.
Applying \eqref{eq:det}
directly to Yang's template gives
\[
 \datum{cThree}{\frac{28548744}{114193338}}
 =\datum{cDigits}{0.250003586}\ldots .
\]

Let $w$ be the probability vector obtained by normalizing the following
integer masses in reading order, and let $l$ be its value in
\eqref{eq:det}.
{\small
\[
\begin{array}{rrr}
 \datum{yangWeights}{409198382123437463505092 & 165741685244625731954913 & 705921193333886019433293\\
 3240840072869527438778561 & 3204699450615038576534182 & 153465374541620641574886\\
 414273362806622889109237 & 702317330549057466011930 & 1003543147916183773097905}
\end{array}
\]
}
\begin{proposition}\label{prop:yang}
For these fixed edges the recursive quotient has a unique maximizing
probability vector. Its value lies in $[l,l+\datum{radius}{10^{-40}}]$.
Its decimal expansion starts
with $\datum{yangPrefix}{0.250004639201}$.
\end{proposition}
\begin{proof}
Put $D=(\sum x_i)^3-\sum x_i^3$ and $E=\sum_{ijk\in F}x_ix_jx_k$
with unordered edges. On the boundary the certificate proves
$D-6E/q\ge0$ for $q=\datum{face}{\frac{100000}{399994}}<l$.
Start each coordinate face with its unit rays. At a split replace
one of two rays by their sum in one child, the other in the second child.
Comparing their coefficients proves coverage. On the
$\datum{leaves}{16}$ leaves of this subdivision, substitute
$x=\sum_i y_i R_i$ in the current rays. The checker expands
\[
 10^8(D-6E/q)-\sum_i y_i\,y^T Q_i y
\]
over ordered triples, collecting like monomials. All coefficients are
nonnegative. Each $Q_i$ has positive rational Schur pivots before
padding a missing coordinate by zeros. This proves the face assertion.
At a simplex vertex extend the quotient by zero, since $E$ vanishes at
least quadratically in the remaining mass and $D$ linearly.

Let $r$ be the right endpoint and put $P=rD-6E$.
Join $w$ to any boundary point $w+d$. Write $u$ for the first eight
coordinates of $d$, the last being minus their sum. If the constant,
linear and quadratic terms of $P(w+td)$ are $p,tG^Tu,t^2u^THu$,
the checker verifies by exact elimination that
$\left(\begin{smallmatrix}p&G^T\\G&H\end{smallmatrix}\right)$ is positive
definite. Eliminating the cubic term gives
\[
 P(w+td)=t^3P(w+d)+(1-t)
 [(1+t+t^2)p+t(1+t)G^Tu+t^2u^THu].
\]
The bracket is the form at $((1+t)/2,tu)$ plus
$[1+t+t^2-(1+t)^2/4]p>0$ for $0\le t\le1$.
This proves the enclosure. The maximum is attained in the interior.
At the optimum $r_*$, two distinct interior zeros of $r_*D-6E$
would be double roots on their line. The cubic would vanish along that
line, contradicting the strict bound at a nonvertex boundary endpoint.
\end{proof}

\subsection{Cyclic controls and larger blocks}

A third choice of masses on the nine rows of Section~\ref{sec:cyclic}
gives the control value $\datum{control}{0.250180791}\ldots$.
The masses, in the same order, are
{\small
\[
 \datum{controlWeights}{(73002672,73002672,212342919,173673495,173673495,81598911,81598911,65553462,65553462)}.
\]
}
The two larger blocks have $\datum{rowsA}{45}$ and $\datum{rowsB}{211}$
rows. Applying the three-copy cyclic construction
to each block and testing the three separations on the expanded matrices
gives respectively
$\datum{typesA}{135}$ and $\datum{typesB}{633}$ types with
$\datum{edgesA}{97623}$ and $\datum{edgesB}{10424110}$ edges.
Rounding their recursive densities down gives
$\datum{roundA}{0.250182398}$ and $\datum{roundB}{0.250182521}$,
respectively. Evaluating \eqref{eq:cyclic} independently gives the same
exact fractions, recorded in Appendix~\ref{app:ledger}.

\subsection{The nested rational construction}
The nested construction allows partially random boundaries alongside
recursive classes. The first row below gives the parameters for the
outer level and the second for every subsequent level. All entries
are in units of $10^{-6}$.
{\small
\[
\begin{array}{rrrrrrrrr}
 \toprule
 p&q&c&h&a&\lambda&t&u_-&g\\ \midrule
 \datum{outerParams}{2409694&923035&5211520&2953420&1087802&1836427&388188&0&327567}\\
 \datum{innerParams}{3620656&1129145&7056453&3679468&1414588&1916968&1000000&747915&324390}\\
 \bottomrule
\end{array}
\]
}
In a block of mass
$W=2+2p+2q+c$ distinguish $u,v$ of unit mass with $v\to u$.
The remaining classes $A,B,Q,T,C$ have masses $p,p,q,q,c$.
Their bit strings in order $(b_{ui},b_{iu},b_{vi},b_{iv})$ are
$\datum{states}{1011,0001,1000,1101,0110}$.
Use arrows $A\to Q$, $T\to B$, all of $A,Q$ towards $B,T$,
$C\to A$ and $B\to C$. Complement rows $A,B,Q,T$ within the block
after specifying its internal laws, before attaching it to its parent.
The outer three-cycle reverses $u$ to the next $v$ as before.

Split $C$ cyclically as $J,X,Y$ of masses $h,s,s$ with $s=(c-h)/2$.
Put the repeating block of mass $W'$ in $J$ at scale $b=h/W'$.
Divide $Q,T$ at mass $b\lambda$ and $X,Y$ at mass $a$, indexing the
first part by zero and the remainder by one. An arrow of probability
$r$ means the opposite arrow otherwise. Use $Q_0\to Q_1,T_1\to T_0$
with probability $g$. Use $J\to Q,T\to J$ except that $Q_0$ points
to the child $u$ and the child $v$ points to $T_0$. Put
$X_1\to X_0,Y_0\to Y_1$. Give $Q\to Y_i,X_i\to T$ probabilities
$(1,t)$ for $i=0,1$, and $Q\to X_i,Y_i\to T$ probabilities $(0,u_-)$.
Initially fill terminal classes fairly.

Let $E_j$ be the unordered internal weight from \eqref{eq:direct}
excluding triples wholly in $J$ at level $j=0,1$. For two points
inside $J$ the outside point cannot separate two child nonports, so
only pairs involving a child port need their internal law. This justifies
using a single child layer in the census. At either level
$u,v,A,B,X_0,Y_0$ have deterministic exterior laws, also at all ancestors.
Their cube sum is $S_j=2(1+p^3+a^3)$ at that level.
With $b$ the initial scale and $\beta$ the repeating scale, put
\[
 E=E_0+b^3 E_1/(1-\beta^3),\qquad
 S_*=S_0+b^3 S_1/(1-\beta^3).
\]
The missing all-child terms give these geometric series. The verifier
checks all probability ranges, the deterministic incidences,
$0<\beta<1$ and $0<S_*<W^3$. The two compatible port masses after
switching are both $c+p$ by the five strings. The total unordered
weight is therefore $W^3+3(E+2(c+p)-W)$. Restart the entire construction
in each specified terminal class. By \eqref{eq:restart} the result is
\[
 \qt+\frac{6(E+2(c+p)-W)-W^3/4}{9W^3-S_*}
 \ge \datum{kernel}{0.250182538}.
\]
The exact fraction is given in Appendix~\ref{app:ledger}.
Infinite descent in $J$ has probability zero. At each restart the
probability of a pair staying together is at most the probability
of choosing the same outer block, so this also defines finite samples.

\subsection{Prices in the terminal model and search results}

For the price test replace the nested interior by a terminal $C$.
With $K=y(4-y)$ and $D=2+(y+y^2)/5+20/(4-y)$, choose the root
$y=\datum{pricepoint}{1.033887264389173}\ldots$ of $K'D-2KD'=0$ in
$[0,2]$. The left side decreases there since its derivative is
$-2D-K'D'-2KD''<0$. Put $v_*=K/5$ and set
\[
 p=(3D/2-2-y+2v_*)/5,\quad q=(p+y-1-v_*)/2,\quad c=2+p+2q-y .
\]
Use $Q\to C$ and $C\to T$ with probability $(c-q-2)/(2c)$.
In order $A,Q,B,T,C$ the core masses are $m=(p,q,p,q,c)$ and the
outgoing minus incoming core masses are $g=(y-2,-2,2-y,2,0)$.

At fixed total mass, differentiate the unordered edge weight per block
including the two boundary gains, before recursion. Up to constant terms
this objective is
\[
 \sum_i m_i L_i+\sum_{i,j}m_i m_j P_{ij}B_{ij}
 -\tfrac{1}{8}\sum_i m_i g_i^2 .
\]
Here $P_{ij}$ is the probability of the core arrow $i\to j$.
$B_{ij}$ counts ports separating $i,j$ with return bits $1,0$,
respectively. $L_i$ counts the successful triple with both ports plus
the larger number of boundary witnesses in the two row gauges.
The last term counts the variable part of the cyclic tournament weight
as in Proposition~\ref{prop:capacity}.

Transfer infinitesimal mass from $C$ to state $i$. Optimizing the new
arrows gives the derivative $A_i-A_C$, where
\[
 A_i=\min_h\left\{L_i+h^2/8+
 \sum_j m_j\max\left(B_{ij}-(h-g_j)/4,B_{ji}+(h-g_j)/4\right)\right\}.
\]
Indeed the tangent to the negative square at signed degree $h$ gives
the two alternatives for each arrow. At a minimum the one-sided slopes
bracket zero, so tied arrows can be mixed to realize degree $h$ and
make the tangent exact. The verifier brackets $y$ between the printed
prefix and that prefix plus $10^{-15}$ and checks the slopes at the
left endpoint. On $[1,2]$ the formulas give $|p'|,|q'|<3$, $|c'|<10$,
$|g'_j|\le1$ and $\sum m_j<21$. The minimizing $h$ is a signed degree,
so $|h|\le21$. Each maximum in the sum is then bounded by $8$ in
absolute value and is $1/4$-Lipschitz in $y$ at fixed $h$. Thus each
price difference has Lipschitz constant at most
$2(22\cdot8+21/4)<500$. This error allowance preserves every unused
state's negative sign.

\paragraph{Scope of the search.}
Testing all $\datum{nprice}{16}$ possible four-bit incidences in the
terminal two-port model gives negative relative prices for the
$\datum{unused}{11}$ unused states.
This is a first-order test in that family. The discrete searches logged $\datum{multiruns}{1158}$ runs
with several ports and $\datum{freeruns}{3444}$ unrestricted runs,
including continuations. The continuous search started
$\datum{runs}{240}$ trajectories, allowing all off-diagonal pair
laws and all weights to vary before fixing incidences for recursion.
Only $\datum{beats}{8}$ exceeded the nested benchmark, all from
nested seeds. These observations establish neither local rigidity nor
a global upper bound.

\section{Seven-vertex searches and diagnostic tests}\label{app:seven}

\subsection{Discovery and the unresolved optimum}

The first search started with random factors. It used an augmented
Lagrangian over the full universe, keeping presentations with
a least deletion, including ties. For scores $s_i$, multipliers
$\lambda_i$ and penalties $r_i>0$, the fitted threshold $a$ solves
$\sum_i r_i(s_i+\lambda_i/r_i-a)_+=1$, by differentiation of
$a+\sum_i r_i(s_i+\lambda_i/r_i-a)_+^2/2$.
Only the rescanned maximum certifies a bound. With pooled $(3,5)$
columns and $\datum{rankC}{32}$ factor rows at $(5,6)$ the maximum
rounded up to $\datum{dualC}{0.251086978}$.
Giving each $(3,5)$ flag its own column and increasing the five-root
row count to $\datum{rankD}{80}$ reduced the upper bound to
$\datum{dualD}{0.251069256}$, again rounded up. Appendix~\ref{app:ledger}
gives both exact maxima.
A linear refit rescaled old blocks and used $\datum{increments}{193}$
positive PSD increments. The final largest five-root factor has
$\datum{rankE}{96}$ rows. These counts concern factors before adding
the identity.

\subsection{Obstructions for the trial laws}

The following tests concern particular laws and factors. We took the
union of the supports of the mean and selected trial laws from the
unpooled search. We added new candidates in increasing order of
slack for the unpooled certificate, breaking ties by presentation
index, until the pool contained $\datum{pool}{85000}$ presentations.
In the odd-root families alone
$\datum{missing}{99666}$ flags touched by an off-diagonal entry lacked
a diagonal, with counts $\datum{byroot}{0,\ 2135,\ 97531}$ at one,
three and five roots, respectively. A PSD matrix
must have zero row at every zero diagonal by its two-by-two minors.
Ordinary placement coefficients are nonnegative, so rows forcing such
an off-diagonal entry can be removed, taking account of root
automorphisms. Iteration left $\datum{survive}{26402}$ presentations.
This preserves feasibility only within the starting pool.

Let $\nu$ be the trial law obtained by normalizing the integer
masses of an attempted solution of the ordinary relaxation on the
surviving pool, with target density $\datum{target}{0.251000}$.
The moment matrix has a negative principal minor at type $\datum{badtype}{804}$ on flags
$\datum{badflags}{280,224}$. The three entries in the upper triangle,
up to common positive scale, are
\[
 \datum{minor}{434487671160600,\ 1989022946311,\ 56507794}.
\]
In this scale the determinant is
$-\datum{det}{3{,}931{,}660{,}341{,}134{,}208{,}262{,}792{,}321}$.

\paragraph{A selective extension inequality.}
Let $g$ be the nonnegative slack of the preceding unpooled certificate,
its maximum minus its score. Fix six roots of type $\sigma$. For two
extension flags $i,j$, only the two bits on the new pair are missing.
Let $C^\sigma_{ij}$ be the minimum, over their four choices, of the
average slack after deleting one of the six roots. Use one common
choice for all six deletions. For any genuine limiting law,
\begin{equation}\label{eq:cross}
 \E g\ \ge\ \E_R z_R^TC^\sigma z_R ,
\end{equation}
where $\sigma$ is the type of $R$ and the right side is understood as a limit of finite averages. Indeed
each cross-deletion is a uniform seven-sample, and two independent
extensions have common conditional distribution $z_R$ given the actual
roots in the host. Coincidences cost $o(1)$.

For every selected type take a linear minorant
$a^\sigma\cdot z\le z^TC^\sigma z$ on the probability simplex and use
zero on the other types. For instance it suffices that
$C^\sigma_{ij}\ge(a_i^\sigma+a_j^\sigma)/2+Q_{ij}$ entrywise with
$Q\succeq0$. Then
\begin{equation}\label{eq:lift}
 \E g\ge \E_{R,x} a^\sigma_{F(R,x)} .
\end{equation}
Here $F(R,x)$ is the aligned extension index. Testing at unit vectors
gives $a_i^\sigma\le C^\sigma_{ii}$.
For $\nu$, use the $\datum{top}{500}$ heaviest root types, with combined
mass approximately $\datum{mass}{0.971005}$. The resulting diagonal
cap satisfies
\[
 \E_\nu C^\sigma_{F(R,x),F(R,x)}-\E_\nu g
 \le -\datum{cap}{39614638881061}\cdot10^{-22}<0 ,
\]
with zero contribution on unselected types. To compute the cap,
average over deletions and root alignments, take the minimum of the
four integer slack sums on each occupied diagonal, divide by six
and weight by the joint type and flag mass.
Thus no minorant of \eqref{eq:lift} on this selection rejects $\nu$.
Substituting the marginal flag vector for $z_R$ in a quadratic form
would require a separate convexity argument.

\paragraph{Mixed moments and curvature.}
For four roots the mixed W/P test uses the four atoms and
$\datum{pointflags}{128}$ flag coordinates. At the preceding unpooled
upper cutoff, the least eigenvalue for $\nu$ at type $\datum{mixedtype}{26}$
lies in
\[
 \datum{mixed}{[-1127382722394,-1127382722392]}\cdot10^{-19}
\]
with type mass included. The Rayleigh quotient of an integer vector
gives the upper bound. For the lower bound we shift by the proposed
endpoint and use the conservative Schur
test of Proposition~\ref{prop:six}, flooring at scale $10^{34}$ and
subtracting the dimension after each rounding.

For the curvature test, normalize the masses of the selected trial
law from the unpooled search. Let $M$ be its moment matrix at type
$\datum{saddletype}{4683}$ and let $v$ be a unit vector in the
direction of an integer vector. Appending a factor row $tv^T$ adds
$t^2v^TMv$ to the fixed weighted score in unscaled real coordinates.
For the certified direction we obtain
\[
 2v^TMv=-\datum{saddle}{\frac{466651620755307553914654330360421}
 {10499999999324317357365006485585689296}} .
\]
To compute $v^TMv$, sum the mass-weighted products of the two integer
entries over placements, then divide by the squared length of the
integer vector, total mass and placement count.
For a rotation of the last $\datum{rotDim}{16}$ factor rows, even adding
the projected penalty correction leaves curvature below
$-\datum{rotated}{0.0000368441}$ on the supplied active set.
Indeed for a unit combination $u$ the perturbation of the transposed
factor is $tvu^T$. Differentiate each dot product by the product rule.
Profiling the threshold subtracts the weighted mean derivative, so the
extra curvature is bounded by $\max r_i\sum_i(s_i')^2$ on a fixed active
set. We evaluate this correction using the exact dyadic entries of the
factor and a unit vector $u$ proportional to an integer vector.
The rotation bound is conditional on the chosen active set and the
penalty cap $\max r_i\le\datum{penalty}{24000}$.
Neither the original active set nor stationarity is certified. This
diagnostic alone proves no improvement in the maximum.

\section{Exact rational bounds and verification resources}\label{app:ledger}

\paragraph{Exact rational bounds.}
The $\datum{classes}{96}$-class construction and the order-seven
dual certificate in Theorem~\ref{thm:main} give, respectively,
\[
\begin{aligned}
 L&=\datum{lower}{\frac{2082222284460772762379487612619724013771318146310902369233025761}
 {8322806678712709293212988442200483190950000000000000000000000000}},\\[5pt]
 U&=\datum{upper}{\frac{22596229304439784794111391}{90000000000000000000000000}}.
\end{aligned}
\]
Before reduction, the maximum score has denominator
$D=\datum{den}{75600}\cdot10^{24}$ and numerator
\[
 DU=\datum{raw}{18980832615729419227053568440}.
\]
The nested construction of Appendix~\ref{app:lower} gives the lower bound
\[
 \datum{kernelq}{\frac{1947121254783316560872643032915164180011570129375718799604439866301728427}
 {7782802375950740522823391009948414740415765174655342301054234472000000000}} .
\]

The primal values below are lower bounds for the indicated relaxations.
The dual values are upper bounds for $\pil$.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Certificate & Exact value\\
\midrule
Order six, primal $\mathrm{O}$ & $\displaystyle\datum{po}{\frac{503191999999999919}{1999999999999999740}}$\\[7pt]
Order six, primal $\mathrm{OML}$ & $\displaystyle\datum{pair}{\frac{251580000000000063}{999999999999999850}}$\\[7pt]
Order six, primal $\mathrm{OWML}$ & $\displaystyle\datum{before}{\frac{251571999999999831}{999999999999999590}}$\\[7pt]
Order six, primal $\mathrm{OWMLEP}$ & $\displaystyle\datum{pall}{\frac{42260399999999995144}{167999999999999982015}}$\\
\midrule
Order six, ordinary dual & $\displaystyle\datum{sixfrac}{\frac{2515967559252354625201901}{10000000000000000000000000}}$\\[7pt]
Order six, strengthened dual & $\displaystyle\datum{integral}{\frac{707562149343264722187402187}{2812500000000000000000000000}}$\\[7pt]
Order seven, pooled dual & $\displaystyle\datum{pooled}{\frac{4394022104146717432477517}{17500000000000000000000000}}$\\[7pt]
Order seven, unpooled dual & $\displaystyle\datum{unpooled}{\frac{52724543748683551755594817}{210000000000000000000000000}}$\\
\midrule
$\datum{typesA}{135}$-type construction & $\displaystyle\datum{cyclicA}{\frac{1124236257271875663709737545024729}{4493666472113159312848253058581966}}$\\[7pt]
$\datum{typesB}{633}$-type construction & $\displaystyle\datum{cyclicB}{\frac{978674352421300817742901156465}{3911841430087886558030299148298}}$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Verification resources.}
Times are for the full computations listed below. Memory figures
give peak resident size for the dual verification process alone.
A dash indicates that no measurement is reported.
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Computation & Time (s) & Peak memory (bytes)\\
\midrule
Yang's template and cyclic constructions & $<1$ & ---\\
Orders four to six, exact verification & $\datum{wallB}{3.34}$ & ---\\
Finite and nested constructions & $\datum{wallC}{0.6}$--$\datum{wallCb}{1.8}$ & ---\\
Order six, strengthened primal and dual & $\datum{wallD}{9.21}$--$\datum{wallDb}{10.42}$ & ---\\
Order seven, pooled dual & $\datum{wallE}{34.919}$ & $\datum{rssE}{2137653248}$\\
Order seven, unpooled dual & $\datum{wallF}{34.340}$ & $\datum{rssF}{2137653248}$\\
Order seven, final verification & $\datum{wallH}{132.93}$ & $\datum{rssH}{1230323712}$\\
\bottomrule
\end{tabular}
\end{center}
The pooled time includes an additional offset calculation.
Of the total time for the final verification, the exhaustive scan took
$\datum{scan}{31.532}$ seconds. The separate primal process peaked at
$\datum{rssP}{1514782720}$ bytes.

\section*{Declaration of AI Assistance}
AI systems assisted with mathematical exploration, construction search,
optimization, adversarial auditing and preparation of the manuscript.
The bounds reported here were checked independently of the search
procedures by standalone, solver-free integer and rational verifiers,
including exact coefficient and sign checks for the algebraic cases.
The computational checks do not constitute independent peer review.

\end{document}